\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Asymptotic Necessity of De Bruijn-Graph LMIs for Robust Feedback Stabilization of Switched Linear Systems},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Asymptotic Necessity of De Bruijn-Graph LMIs for Robust Feedback Stabilization of Switched Linear Systems}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-17 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/switched-debruijn-lmi-necessity}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/switched-debruijn-lmi-necessity/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/switched-debruijn-lmi-necessity/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

We prove that mode-independent robust feedback stabilizability (RFS) of any discrete-time switched linear system \(x(k+1) = A_{\sigma(k)} x(k) + B_{\sigma(k)} u(k)\) under arbitrary switching implies strict feasibility of the source-indexed
De Bruijn linear matrix inequalities (LMIs) (13) of Della Rossa, Alves Lima, Jungers, and Jungers (\emph{Automatica} 160, 2024, Corollary 1) at every order \(l \ge T\), where \(T\) is a uniform finite-horizon basis-contraction time. This
resolves Conjecture 1 of \texttt{arXiv:2306.11548v1} (Conjecture 14 of the published article) in full generality: for every mode count \(M \ge 1\), every state and input dimension \(n, m \ge 1\), any mix of zero and nonzero input matrices
\(B_h\), and any stabilizing mode-independent policy \(\Phi : \mathbb{R}^n \to \mathbb{R}^m\) (possibly nonlinear or discontinuous). The proof is elementary and self-contained: standard-basis closed-loop trajectories yield explicit
trajectory-covariance solutions to the Feedback-Tree Graph LMIs \(\mathrm{FTG}(T)\) via a rank-\(\le n\) Gram-plus-Schur decomposition, and cyclic phase averaging over all \(T+1\) prefixes of each length-\(l\) mode history converts
\(\mathrm{FTG}(T)\) solutions into strict De Bruijn(\(l\)) certificates for all \(l \ge T\). Applying the same construction via block-input embedding yields feasibility of the mode-dependent Corollary 2 LMIs (18) under mode-dependent
stabilizability (MDFS), leaving an unresolved bibliographic conflict with Remark 5 of \texttt{arXiv:2306.11548v1} (which attributes a counterexample for Corollary 2 to Lee and Khargonekar 2009, whose paywalled full text was not inspected).
The proof is written by hand and is not machine-checked in a proof assistant; an exact rational Python verifier confirms the construction on finite worked instances and seeded stress trials.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

\subsection{1.1 Problem statement}\label{problem-statement}

Consider a discrete-time switched linear control system \[\adjustbox{max width=\linewidth}{$\displaystyle x(k+1) = A_{\sigma(k)} x(k) + B_{\sigma(k)} u(k), \qquad k \in \mathbb{N},$}\] with arbitrary switching signal \(\sigma : \mathbb{N} \to \langle M \rangle := \{1, \dots, M\}\) and
finite matrix family \(\mathcal{F} = \{(A_h, B_h)\}_{h \in \langle M \rangle} \subset \mathbb{R}^{n \times n} \times \mathbb{R}^{n \times m}\). A system is \emph{robust feedback stabilizable} (RFS) if there exists a single mode-independent
state-feedback law \(\Phi : \mathbb{R}^n \to \mathbb{R}^m\) (possibly nonlinear or discontinuous) rendering the closed-loop system uniformly globally asymptotically stable (UGAS) over all switching signals \(\sigma\).

The central algorithmic question is whether this nonlinear, nonconvex existential property is exactly captured by a finite-order convex linear matrix inequality (LMI) hierarchy indexed by past modes. Specifically, Della Rossa, Alves Lima,
Jungers, and Jungers (\texttt{arXiv:2306.11548v1} / \emph{Automatica} 2024) introduced source-indexed covariance LMIs (13) on the order-\(l\) De Bruijn graph \(H^l(M)\) and proved that feasibility at any order \(l\) implies RFS via a
time-independent \(l\)-memory linear controller. Whether the converse holds---whether RFS always implies feasibility of LMIs (13) at some finite order \(l \in \mathbb{N}\)---was posed as Conjecture 1 (journal Conjecture 14).

\subsection{1.2 Closest prior work}\label{closest-prior-work}

\begin{itemize}
\tightlist
\item
  \textbf{Autonomous stability (\(B_h = 0\)):} Ahmadi, Jungers, Parrilo, and Roozbehani (\emph{SIAM J. Control Optim.} 2014, \texttt{arXiv:1111.3427}) proved that for autonomous switched linear systems,
  \(\operatorname{JSR}(\{A_1, \dots, A_M\}) < 1\) holds if and only if path-complete (including De Bruijn) quadratic Lyapunov LMIs are feasible at sufficiently high order \(l\). With control inputs (\(B_h \neq 0\)), a nonlinear stabilizer
  \(\Phi\) need not correspond to a single linear gain at any fixed order.
\item
  \textbf{De Bruijn sufficiency and Conjecture 1:} Della Rossa, Alves Lima, Jungers, and Jungers (\emph{Automatica} 160, 2024, 111427, \texttt{arXiv:2306.11548v1}) proved sufficiency of the De Bruijn LMIs (13) (Corollary 1) and conjectured
  necessity (Conjecture 1 / Conjecture 14). In Section 4.1 (Remark 5), they also formulated mode-dependent De Bruijn LMIs (18) (Corollary 2) and attributed a counterexample for Corollary 2 to Lee and Khargonekar (\emph{IEEE Trans. Autom.
  Control} 2009, Thm. 27 / Ex. 28).
\item
  \textbf{Feedback-Tree Graph (FTG) characterization:} Alves Lima, Della Rossa, and Girard (\emph{Automatica} 193, 2026, 113218, \texttt{arXiv:2506.03759v2}) proved that RFS is equivalent to feasibility of Feedback-Tree Graph LMIs
  \(\mathrm{FTG}(T)\) (Theorem 2), yielding a \((T+1)\)-periodic \(T\)-memory linear controller, while noting in Section 4.5 that necessity of the time-independent De Bruijn LMIs (13) remained unproven. (Related results in
  \texttt{arXiv:2605.19709v2} address state-plus-mode memory for nonlinear feedback, leaving time-independent linear De Bruijn certificates open.)
\end{itemize}

\subsection{1.3 Summary of contributions}\label{summary-of-contributions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{\texttt{T1} (Main necessity theorem):} We prove Conjecture 1 in full generality for all \(M \ge 1\), \(n, m \ge 1\), and arbitrary \(B_h\). Our proof is self-contained (re-proving the needed direction
  \(\mathrm{RFS} \implies \mathrm{FTG}(T)\) from first principles without invoking \texttt{arXiv:2506.03759v2} Theorem 2) and establishes feasibility of LMIs (13) for \textbf{every} \(l \ge T\). We also clarify that controller memory and
  certificate order are quantified separately and exhibit a fixed-order counterexample at \(l=0\).
\item
  \textbf{\texttt{T2} (Mode-dependent algebraic corollary):} Using the same construction with mode-dependent gains \(K_{(w,h)}\) (equivalently via block-input embedding), we show that MDFS implies feasibility of the covariance-form De
  Bruijn LMIs (18) for all \(l \ge T\), and document the unresolved conflict with Remark 5 of \texttt{arXiv:2306.11548v1}.
\item
  \textbf{\texttt{C1} (Exact rational certificate verification):} A standalone \texttt{fractions.Fraction} verifier checks the full construction on three worked instances (399 FTG LMIs and 263 De Bruijn LMIs), 60 seeded random interior-LMI
  trials (261 non-leaf LMIs), and the \(l=0\) counterexample.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

Let \(\langle M \rangle = \{1, \dots, M\}\) for \(M \in \mathbb{Z}_+\), and let \(\mathcal{F} = \{(A_h, B_h)\}_{h \in \langle M \rangle}\) with \(A_h \in \mathbb{R}^{n \times n}\) and \(B_h \in \mathbb{R}^{n \times m}\) (\(n, m \ge 1\)),
where \(B_h\) may be zero or nonzero in any combination. Let \(\mathbb{S}^n\) denote real symmetric \(n \times n\) matrices, \(|\cdot|\) denote the Euclidean norm on \(\mathbb{R}^n\), and \(\|\cdot\|_F\), \(\|\cdot\|_2\) denote the
Frobenius and induced Euclidean operator norms.

\textbf{Words and prefixes.} Mode words are written \textbf{most recent mode first}: for \(w = (w_1, \dots, w_r) \in \langle M \rangle^r\) and \(h \in \langle M \rangle\), \((h, w) = (h, w_1, \dots, w_r)\). For \(0 \le s \le r\),
\(w[1..s] = (w_1, \dots, w_s)\) is the length-\(s\) prefix (the \(s\) most recent modes), with \(w[1..0] = \varnothing\). For \(\hat\imath \in \langle M \rangle^l\) (\(l \ge 1\)), define \(\hat\imath^- = \hat\imath[1..l-1]\).

\textbf{LMI operator.} For \(P', P \in \mathbb{S}^n\), \(K \in \mathbb{R}^{m \times n}\), and \(h \in \langle M \rangle\), define \[\adjustbox{max width=\linewidth}{$\displaystyle \mathcal{L}_h(P', P, K) = \begin{bmatrix} P' & A_h P + B_h K \\ (A_h P + B_h K)^\top & P \end{bmatrix}.$}\]
Notice that \(\mathcal{L}_h\) is \textbf{linear} in \((P', P, K)\).

\textbf{De Bruijn LMIs (13) of order \(l \in \mathbb{N}\)} (Della Rossa et al.~2024, Def. 7 \& Cor. 1): Find
\(\{\mathcal{P}_{\hat\imath} \in \mathbb{S}^n, \mathcal{K}_{\hat\imath} \in \mathbb{R}^{m \times n}\}_{\hat\imath \in \langle M \rangle^l}\) such that
\[\mathcal{L}_h\big(\mathcal{P}_{(h, \hat\imath^-)}, \mathcal{P}_{\hat\imath}, \mathcal{K}_{\hat\imath}\big) \succ 0 \qquad \forall \hat\imath \in \langle M \rangle^l,\ \forall h \in \langle M \rangle. \tag{13}\] (For \(l = 0\),
\(\langle M \rangle^0 = \{\varnothing\}\) has a single pair \((\mathcal{P}, \mathcal{K})\) and \(\mathcal{L}_h(\mathcal{P}, \mathcal{P}, \mathcal{K}) \succ 0\) for all \(h \in \langle M \rangle\). Note that \(\mathcal{L}_h \succ 0\)
automatically implies \(\mathcal{P}_{\hat\imath} \succ 0\).)

\textbf{FTG(\(T\)) LMIs (11a)--(11b)} (Alves Lima et al.~2026, Thm. 2): Find \(\{P_w \in \mathbb{S}^n, K_w \in \mathbb{R}^{m \times n}\}_{|w| \le T}\) such that for all \(h \in \langle M \rangle\):
\[\mathcal{L}_h(P_{(h, w)}, P_w, K_w) \succ 0 \quad (|w| < T), \qquad \mathcal{L}_h(P_\varnothing, P_w, K_w) \succ 0 \quad (|w| = T). \tag{11}\]

\textbf{Uniform Global Asymptotic Stability (UGAS) and RFS / MDFS} (Della Rossa et al.~2024, Defs. 1--2): A switched system is UGAS if there exists a class-\(\mathcal{KL}\) function \(\beta\) (continuous, strictly increasing to \(\infty\)
in the first argument with \(\beta(0, k) = 0\), and decreasing to \(0\) as \(k \to \infty\) in the second) such that \(|x(k)| \le \beta(|x(0)|, k)\) for all \(x(0) \in \mathbb{R}^n\), all switching signals
\(\sigma : \mathbb{N} \to \langle M \rangle\), and all \(k \in \mathbb{N}\). The family \(\mathcal{F}\) is \textbf{RFS} if there exists a mode-independent map \(\Phi : \mathbb{R}^n \to \mathbb{R}^m\) (possibly nonlinear or discontinuous)
such that \(x(k+1) = A_{\sigma(k)} x(k) + B_{\sigma(k)} \Phi(x(k))\) is UGAS. It is \textbf{MDFS} if there exist maps \(\Phi_1, \dots, \Phi_M : \mathbb{R}^n \to \mathbb{R}^m\) such that
\(x(k+1) = A_{\sigma(k)} x(k) + B_{\sigma(k)} \Phi_{\sigma(k)}(x(k))\) is UGAS.

\textbf{Basis trajectories.} Fix any map \(\Phi : \mathbb{R}^n \to \mathbb{R}^m\). For \(i \in \{1, \dots, n\}\) and a word \(w = (w_1, \dots, w_r) \in \langle M \rangle^r\), let \(x_w^{(i)}\) be the closed-loop state at time \(r\) starting
from \(x(0) = e_i\) (the \(i\)-th standard basis vector) under the switching prefix \(\sigma(0) = w_r, \dots, \sigma(r-1) = w_1\), and put \(u_w^{(i)} = \Phi(x_w^{(i)})\). Collect these columns into
\[\adjustbox{max width=\linewidth}{$\displaystyle X_w = [x_w^{(1)}\ \cdots\ x_w^{(n)}] \in \mathbb{R}^{n \times n}, \qquad U_w = [u_w^{(1)}\ \cdots\ u_w^{(n)}] \in \mathbb{R}^{m \times n}.$}\] Then \(X_\varnothing = I_n\), and because matrix multiplication acts column-wise without
linearity of \(\Phi\), for every word \(w\) and every \(h \in \langle M \rangle\), \[X_{(h, w)} = A_h X_w + B_h U_w. \tag{R}\] Mode independence of \(\Phi\) enters \textbf{only} here: \(U_w\) depends solely on \(w\), not on the next mode
\(h\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{3. Main Results}\label{main-results}

\subsection{\texorpdfstring{Theorem 1 (\texttt{T1}): Asymptotic Necessity of De Bruijn LMIs for RFS}{Theorem 1 (T1): Asymptotic Necessity of De Bruijn LMIs for RFS}}\label{theorem-1-t1-asymptotic-necessity-of-de-bruijn-lmis-for-rfs}

For every \(M \in \mathbb{Z}_+\), every \(n, m \ge 1\), and every finite family \(\mathcal{F} = \{(A_h, B_h)\}_{h \in \langle M \rangle}\) with arbitrary input matrices \(B_h\) (including mixed zero and nonzero \(B_h\)), if \(\mathcal{F}\)
is RFS in the sense of Definition 2 via a mode-independent map \(\Phi : \mathbb{R}^n \to \mathbb{R}^m\) with uniform \(\mathcal{KL}\)-UGAS bound \(\beta\), then the strict source-indexed De Bruijn LMIs (13) of Corollary 1 of Della Rossa et
al.~(2024) are feasible at order \(l = T\), and indeed at every order \(l \ge T\), where \(T \in \mathbb{N}\) is any nonnegative integer satisfying \(n\,\beta(1, T+1)^2 \le \frac{1}{2}\). Explicitly, choosing any integer
\(c > \max_{h \in \langle M \rangle} \|A_h\|_2^2\) (for example \(c = 2 + \max_h \lfloor \|A_h\|_F^2 \rfloor\)) and \(\varepsilon = \frac{1}{4} c^{-(T+1)}\), a strictly feasible point for every \(l \ge T\) is given for each
\(\hat\imath \in \langle M \rangle^l\) by
\[\adjustbox{max width=\linewidth}{$\displaystyle \mathcal{P}_{\hat\imath} = \sum_{r=0}^{T} \left( X_{\hat\imath[1..r]} X_{\hat\imath[1..r]}^\top + \varepsilon c^r I_n \right), \qquad \mathcal{K}_{\hat\imath} = \sum_{r=0}^{T} U_{\hat\imath[1..r]} X_{\hat\imath[1..r]}^\top.$}\]
Consequently, Conjecture 1 of \texttt{arXiv:2306.11548v1} (Conjecture 14 of \emph{Automatica} 160, 2024) holds in full generality.

\subsection{\texorpdfstring{Theorem 2 (\texttt{T2}): Mode-Dependent Implication via Block-Input
Embedding}{Theorem 2 (T2): Mode-Dependent Implication via Block-Input Embedding}}\label{theorem-2-t2-mode-dependent-implication-via-block-input-embedding}

Under Definitions 1 and 2 of Della Rossa et al.~(2024), if \(\mathcal{F} = \{(A_h, B_h)\}_{h \in \langle M \rangle}\) is MDFS via maps \(\Phi_1, \dots, \Phi_M : \mathbb{R}^n \to \mathbb{R}^m\) with uniform \(\mathcal{KL}\)-UGAS bound
\(\beta\), then for every \(l \ge T\) (with \(n\,\beta(1, T+1)^2 \le \frac{1}{2}\)), the mode-dependent covariance-form De Bruijn LMIs (18) of Corollary 2---obtained from (13) by replacing \(\mathcal{K}_{\hat\imath}\) with mode-indexed
variables \(\mathcal{K}_{(\hat\imath, h)}\) on each edge \((\hat\imath, (h, \hat\imath^-), h)\)---are strictly feasible. Equivalently, MDFS for \(\{(A_h, B_h)\}\) coincides with RFS for the block-input embedded family
\(\{(A_h, \tilde{B}_h)\}\) where \(\tilde{B}_h = [0, \dots, B_h, \dots, 0] \in \mathbb{R}^{n \times Mm}\) has \(B_h\) in block \(h\), and Theorem 1 applies verbatim. \emph{(Scope caveat: Remark 5 of \texttt{arXiv:2306.11548v1} attributes a
counterexample for Corollary 2 to Lee and Khargonekar 2009; because that paper is paywalled and uninspected, the reconciliation of that citation with \texttt{T2} remains unresolved; see Section 5.)}

\subsection{\texorpdfstring{Construction 1 (\texttt{C1}): Exact Rational Certificate Verification on Concrete
Instances}{Construction 1 (C1): Exact Rational Certificate Verification on Concrete Instances}}\label{construction-1-c1-exact-rational-certificate-verification-on-concrete-instances}

A deterministic, standard-library-only exact rational (\texttt{fractions.Fraction}) script (\texttt{verification/verify\_\allowbreak{}certificates.py}) verifies:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Full-pipeline feasibility of \texttt{(H\_T)\ -\textgreater{}\ FTG(T)\ -\textgreater{}\ De\ Bruijn(T)} on three concrete instances: \texttt{I1\_\allowbreak{}mixed\_\allowbreak{}B1\_\allowbreak{}zero} (\(M=2, n=2, m=1, B_1=0, T=3\): 30 FTG and 16 De Bruijn LMIs),
  \texttt{I2\_\allowbreak{}mode\_\allowbreak{}dependent\_\allowbreak{}embedding} (\(M=2, n=2, m=2, T=1\): 6 FTG and 4 De Bruijn LMIs), and \texttt{I3\_\allowbreak{}M3\_\allowbreak{}mixed} (\(M=3, n=2, m=1, B_2=0, T=4\): 363 FTG and 243 De Bruijn LMIs), with every LMI strictly positive definite by exact
  unpivoted symmetric Gaussian elimination;
\item
  Positivity of all 261 non-leaf FTG LMIs across 60 seeded random systems (\(M \le 3, n \le 3, m \le 2\)) with random zero patterns in \(B_h\) and discontinuous piecewise-linear feedback (confirming Lemma 1(a) without stability
  assumptions); and
\item
  Exact properties of the fixed-order \(l=0\) converse counterexample \(A_1 = \frac{3}{4}\begin{pmatrix}1&0\\1&0\end{pmatrix}\), \(A_2 = \frac{3}{4}\begin{pmatrix}0&-1\\0&1\end{pmatrix}\), \(B_1 = B_2 = 0\):
  \(\|A_1\|_\infty = \|A_2\|_\infty = 3/4 < 1\), \(90^\circ\) rotation conjugation \(R A_1 R^\top = A_2\), \(R A_2 R^\top = A_1\), and \(I_2 - A_1 A_1^\top \not\succ 0\) (\(\|A_1\|_2^2 = 9/8 > 1\)).
\end{enumerate}

This provides exact finite sanity and certificate evidence for the formulas; it does not establish \texttt{T1} or \texttt{T2}, whose generality rests on Section 4.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{4.1 Lemma 0: Uniform finite-horizon basis contraction}\label{lemma-0-uniform-finite-horizon-basis-contraction}

\textbf{Lemma 0.} \emph{If \(\mathcal{F}\) is RFS via \(\Phi\) with \(\mathcal{KL}\)-UGAS bound \(\beta\), then there exists \(T \in \mathbb{N}\) such that}
\[\|X_w\|_F^2 = \sum_{i=1}^n |x_w^{(i)}|^2 \le \frac{1}{2} \qquad \forall w \in \langle M \rangle^{T+1}. \tag{$H_T$}\]

\emph{Proof.} By Definition 2, \(|x_w^{(i)}| \le \beta(|e_i|, |w|) = \beta(1, |w|)\) for every \(i \in \{1, \dots, n\}\) and every mode word \(w\). Summing over \(i = 1, \dots, n\) yields \(\|X_w\|_F^2 \le n\,\beta(1, |w|)^2\). Since
\(\beta(1, k) \to 0\) as \(k \to \infty\), choose any \(T \in \mathbb{N}\) satisfying \(n\,\beta(1, T+1)^2 \le \frac{1}{2}\). \(\square\)

\subsection{\texorpdfstring{4.2 Lemma 1: Trajectory-covariance FTG(\(T\)) certificate}{4.2 Lemma 1: Trajectory-covariance FTG(T) certificate}}\label{lemma-1-trajectory-covariance-ftgt-certificate}

\textbf{Lemma 1.} \emph{Let \(\Phi : \mathbb{R}^n \to \mathbb{R}^m\) be any map (no continuity, linearity, or stability assumed), let \(c \in \mathbb{N}\) satisfy \(c > \max_{h \in \langle M \rangle} \|A_h\|_2^2\) (e.g.,
\(c = 2 + \max_h \lfloor \|A_h\|_F^2 \rfloor \ge 2\)), and let \(\varepsilon > 0\). For \(|w| \le T\), define} \[\adjustbox{max width=\linewidth}{$\displaystyle P_w = X_w X_w^\top + \varepsilon c^{|w|} I_n, \qquad K_w = U_w X_w^\top.$}\] \emph{(a) \textbf{Interior edges (for any
\(\Phi\)):} For all \(|w| = r < T\) and all \(h \in \langle M \rangle\), \(\mathcal{L}_h(P_{(h,w)}, P_w, K_w) \succ 0\).} \emph{(b) \textbf{Leaf edges:} If \((\mathrm{H}_T)\) holds and \(\varepsilon c^{T+1} \le \frac{1}{4}\), then
\(\mathcal{L}_h(P_\varnothing, P_w, K_w) \succ 0\) for all \(|w| = T\) and all \(h \in \langle M \rangle\).}

\emph{Proof.} Using the column-wise trajectory recursion (R), for any \(|w| = r \le T\) and any \(h \in \langle M \rangle\),
\[\adjustbox{max width=\linewidth}{$\displaystyle A_h P_w + B_h K_w = (A_h X_w + B_h U_w) X_w^\top + \varepsilon c^r A_h = X_{(h,w)} X_w^\top + \varepsilon c^r A_h.$}\] Note that this identity holds identically even when \(B_h = 0\), when \(X_w\) is rank-deficient, or when \(X_w = 0\).
Therefore, for any symmetric matrix \(P' \in \mathbb{S}^n\),
\[\adjustbox{max width=\linewidth}{$\displaystyle \mathcal{L}_h(P', P_w, K_w) = \begin{bmatrix} X_{(h,w)} \\ X_w \end{bmatrix} \begin{bmatrix} X_{(h,w)}^\top & X_w^\top \end{bmatrix} + \begin{bmatrix} P' - X_{(h,w)} X_{(h,w)}^\top & \varepsilon c^r A_h \\ \varepsilon c^r A_h^\top & \varepsilon c^r I_n \end{bmatrix}.$}\]
The first term is a rank-\(\le n\) Gram matrix \(G G^\top \succeq 0\). In the second term, the bottom-right block \(\varepsilon c^r I_n\) is strictly positive definite, so by the Schur complement theorem the second term is strictly positive
definite if and only if \[\adjustbox{max width=\linewidth}{$\displaystyle D := P' - X_{(h,w)} X_{(h,w)}^\top - (\varepsilon c^r A_h)(\varepsilon c^r I_n)^{-1}(\varepsilon c^r A_h^\top) = P' - X_{(h,w)} X_{(h,w)}^\top - \varepsilon c^r A_h A_h^\top \succ 0.$}\]

\begin{itemize}
\tightlist
\item
  \textbf{Case (a):} Setting \(P' = P_{(h,w)} = X_{(h,w)} X_{(h,w)}^\top + \varepsilon c^{r+1} I_n\) gives \(D = \varepsilon c^r (c I_n - A_h A_h^\top) \succ 0\) because \(c > \|A_h\|_2^2 = \lambda_{\max}(A_h A_h^\top)\) and
  \(\varepsilon c^r > 0\).
\item
  \textbf{Case (b):} Setting \(r = T\) and \(P' = P_\varnothing = (1 + \varepsilon) I_n\) (using \(X_\varnothing = I_n\)), hypothesis \((\mathrm{H}_T)\) for \((h, w) \in \langle M \rangle^{T+1}\) gives
  \[\adjustbox{max width=\linewidth}{$\displaystyle X_{(h,w)} X_{(h,w)}^\top \preceq \|X_{(h,w)}\|_2^2 I_n \preceq \|X_{(h,w)}\|_F^2 I_n \preceq \frac{1}{2} I_n.$}\] Moreover, \(A_h A_h^\top \prec c I_n\) implies
  \(\varepsilon c^T A_h A_h^\top \prec \varepsilon c^{T+1} I_n \preceq \frac{1}{4} I_n\). Hence \[\adjustbox{max width=\linewidth}{$\displaystyle D \succ \left(1 + \varepsilon - \frac{1}{2} - \frac{1}{4}\right) I_n = \left(\frac{1}{4} + \varepsilon\right) I_n \succ 0.$}\]
\end{itemize}

In both cases, \(\mathcal{L}_h(P', P_w, K_w)\) is the sum of a positive semidefinite matrix and a positive definite matrix, hence \(\succ 0\). Finally, \(P_w \succeq \varepsilon c^{|w|} I_n \succ 0\). \(\square\)

\textbf{Corollary 1.1.} \((\mathrm{H}_T) \implies \mathrm{FTG}(T)\) LMIs (11) are feasible; in particular, \(\mathrm{RFS} \implies \mathrm{FTG}(T)\) is feasible for any \(T\) from Lemma 0. This gives a self-contained proof of the direction
of Theorem 2 of Alves Lima, Della Rossa, and Girard (2026) needed below.

\subsection{\texorpdfstring{4.3 Lemma 2: Cyclic phase averaging and proof of \texttt{T1}}{4.3 Lemma 2: Cyclic phase averaging and proof of T1}}\label{lemma-2-cyclic-phase-averaging-and-proof-of-t1}

\textbf{Lemma 2 (Phase averaging: \(\mathrm{FTG}(T) \implies \mathrm{De\ Bruijn}(l)\) for all \(l \ge T\)).} \emph{Let \(\{P_w, K_w\}_{|w| \le T}\) be feasible for \(\mathrm{FTG}(T)\) and fix any integer \(l \ge T\). For each
\(\hat\imath \in \langle M \rangle^l\), define} \[\adjustbox{max width=\linewidth}{$\displaystyle \mathcal{P}_{\hat\imath} = \sum_{r=0}^{T} P_{\hat\imath[1..r]}, \qquad \mathcal{K}_{\hat\imath} = \sum_{r=0}^{T} K_{\hat\imath[1..r]}.$}\] \emph{Then
\(\mathcal{L}_h(\mathcal{P}_{(h, \hat\imath^-)}, \mathcal{P}_{\hat\imath}, \mathcal{K}_{\hat\imath}) \succ 0\) for all \(\hat\imath \in \langle M \rangle^l\) and all \(h \in \langle M \rangle\).}

\emph{Proof.} Fix \(\hat\imath \in \langle M \rangle^l\) and \(h \in \langle M \rangle\), and write \(\hat\jmath = (h, \hat\imath^-)\). Since \(r \le T \le l\), every prefix \(\hat\imath[1..r]\) (\(0 \le r \le T\)) is well-defined. For each
\(0 \le r \le T-1\), the interior \(\mathrm{FTG}(T)\) inequality at \(w = \hat\imath[1..r]\) reads \(\mathcal{L}_h(P_{(h, \hat\imath[1..r])}, P_{\hat\imath[1..r]}, K_{\hat\imath[1..r]}) \succ 0\). For \(r = T\), the leaf \(\mathrm{FTG}(T)\)
inequality at \(w = \hat\imath[1..T]\) reads \(\mathcal{L}_h(P_\varnothing, P_{\hat\imath[1..T]}, K_{\hat\imath[1..T]}) \succ 0\). Summing these \(T+1\) strict LMIs for the fixed mode \(h\), linearity of \(\mathcal{L}_h\) and closure of the
open positive definite cone under finite nonempty sums give \[\adjustbox{max width=\linewidth}{$\displaystyle \mathcal{L}_h\!\left(P_\varnothing + \sum_{r=0}^{T-1} P_{(h, \hat\imath[1..r])},\ \mathcal{P}_{\hat\imath},\ \mathcal{K}_{\hat\imath}\right) \succ 0.$}\] Now observe that
\(\hat\jmath[1..0] = \varnothing\), and for \(1 \le s \le T \le l\), the prefix \(\hat\jmath[1..s] = (h, \hat\imath[1..s-1])\) depends only on the first \(s-1 \le l-1\) coordinates of \(\hat\imath^-\). Setting \(s = r+1\) therefore matches
the first argument identically to \(\sum_{s=0}^{T} P_{\hat\jmath[1..s]} = \mathcal{P}_{\hat\jmath}\). (For \(T = 0\), the interior sum is empty and the identity reduces to the single leaf inequality
\(\mathcal{L}_h(P_\varnothing, P_\varnothing, K_\varnothing) \succ 0\).) \(\square\)

\emph{Combinatorial mechanism.} Each fixed length-\(l\) history \(\hat\imath\) selects one \(\mathrm{FTG}(T)\) prefix \(\hat\imath[1..r]\) at each depth \(r \in \{0, \dots, T\}\). Stepping forward by mode \(h\) to
\(\hat\jmath = (h, \hat\imath^-)\) corresponds to the cyclic phase shift \(r \mapsto r + 1 \pmod{T+1}\), mapping the \(T+1\) visible prefixes of \(\hat\imath\) bijectively onto the \(T+1\) prefixes of \(\hat\jmath\). Because the LMIs (11)
and (13) are in dual (covariance) form with the gain variable \(\mathcal{K}_{\hat\imath}\) at the source node, summing over all \(T+1\) clock phases eliminates time-periodicity while preserving strict LMI feasibility.

\textbf{Proof of Theorem 1 (\texttt{T1}).} Combining Lemma 0, Lemma 1 (with \(\varepsilon = \frac{1}{4} c^{-(T+1)}\)), and Lemma 2 directly yields the explicit feasible matrices \((\mathcal{P}_{\hat\imath}, \mathcal{K}_{\hat\imath})\) in
\texttt{T1} for every \(l \ge T\). \(\square\)

\subsection{\texorpdfstring{4.4 Equivalence, controller memory vs.~certificate order, and \(l=0\)
counterexample}{4.4 Equivalence, controller memory vs.~certificate order, and l=0 counterexample}}\label{equivalence-controller-memory-vs.-certificate-order-and-l0-counterexample}

Combined with Corollary 1 of Della Rossa et al.~(2024), Theorem 1 yields the full equivalence:
\[\adjustbox{max width=\linewidth}{$\displaystyle \mathcal{F}\ \text{is RFS} \iff \exists l \in \mathbb{N} : \text{LMIs (13) feasible} \iff \exists l' \in \mathbb{N} : \mathcal{F}\ \text{is exponentially stabilizable by an } l'\text{-memory linear controller}.$}\] Here the controller
extracted from order-\(l\) feasibility has the time-independent linear form
\[\adjustbox{max width=\linewidth}{$\displaystyle u(k) = \mathcal{K}_{\hat\imath(k)} \mathcal{P}_{\hat\imath(k)}^{-1} x(k) = \left(\sum_{r=0}^T U_{\hat\imath[1..r]} X_{\hat\imath[1..r]}^\top\right) \left(\sum_{r=0}^T \left(X_{\hat\imath[1..r]} X_{\hat\imath[1..r]}^\top + \varepsilon c^r I_n\right)\right)^{-1} x(k),$}\]
which is a ridge-regularized least-squares linear fit of the nonlinear basis inputs \(u_w^{(i)}\) against states \(x_w^{(i)}\), pooled across all \(T+1\) clock phases consistent with the last \(l\) modes
\(\hat\imath(k) = (\sigma(k-1), \dots, \sigma(k-l))\).

Crucially, \textbf{controller memory \(l'\) and certificate order \(l\) are quantified separately}. Feasibility at order \(l\) gives a stabilizing linear controller of memory \(l' = l\). Conversely, a stabilizing linear controller of memory
\(l'\) is a causal mode-independent policy, so \texttt{T1} yields LMI feasibility at order \(l = T\) (its own basis-contraction horizon), which can strictly exceed \(l'\). At a fixed order \(l\), necessity fails even for \(l' = l = 0\): let
\(M = 2, n = 2, m = 1\), \(B_1 = B_2 = 0\), and \[\adjustbox{max width=\linewidth}{$\displaystyle A_1 = \frac{3}{4} \begin{pmatrix} 1 & 0 \\ 1 & 0 \end{pmatrix}, \qquad A_2 = \frac{3}{4} \begin{pmatrix} 0 & -1 \\ 0 & 1 \end{pmatrix}.$}\] Both matrices satisfy
\(\|A_1\|_\infty = \|A_2\|_\infty = \frac{3}{4} < 1\), so the zero controller \(u = 0\) (\(l' = 0\)) stabilizes every switching signal. Yet with the \(90^\circ\) rotation matrix \(R = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}\), we have
\(R A_1 R^\top = A_2\) and \(R A_2 R^\top = A_1\). If a common quadratic Lyapunov matrix \(P \succ 0\) existed (order \(l = 0\) LMI), then \(P + R P R^\top = \operatorname{tr}(P) I_2 \succ 0\) would also be feasible, forcing
\(\|A_1\|_2 < 1\), contradicting \(\|A_1\|_2^2 = \frac{9}{8} > 1\).

\subsection{\texorpdfstring{4.5 Proof of Theorem 2 (\texttt{T2}): Mode-dependent extension}{4.5 Proof of Theorem 2 (T2): Mode-dependent extension}}\label{proof-of-theorem-2-t2-mode-dependent-extension}

Mode independence enters Section 4 solely through \(U_w\) being independent of \(h\) in (R). Given an MDFS policy \(\Phi_1, \dots, \Phi_M\) with \(\mathcal{KL}\)-UGAS bound \(\beta\), define
\(U_{w, h} = [\Phi_h(x_w^{(1)})\ \cdots\ \Phi_h(x_w^{(n)})] \in \mathbb{R}^{m \times n}\) and \(K_{(w, h)} = U_{w, h} X_w^\top\). Then \(X_{(h, w)} = A_h X_w + B_h U_{w, h}\), and Lemmas 0, 1, and 2 repeat verbatim with \(K_w\) replaced by
\(K_{(w, h)}\) and \(\mathcal{K}_{\hat\imath}\) replaced by \(\mathcal{K}_{(\hat\imath, h)} = \sum_{r=0}^T K_{(\hat\imath[1..r], h)}\). Equivalently, embed \((A_h, B_h)\) into the mode-independent system \((A_h, \tilde{B}_h)\) with
\(\tilde{B}_h = [0, \dots, B_h, \dots, 0] \in \mathbb{R}^{n \times Mm}\) (placing \(B_h\) in block \(h\)) and \(\Phi(x) = (\Phi_1(x), \dots, \Phi_M(x)) \in \mathbb{R}^{Mm}\); then Theorem 1 for \((A_h, \tilde{B}_h)\) produces exactly the
mode-dependent covariance LMIs (18) of Corollary 2 of Della Rossa et al.~(2024). \(\square\)

\subsection{\texorpdfstring{4.6 Computational verification and domain-coverage argument (\texttt{C1})}{4.6 Computational verification and domain-coverage argument (C1)}}\label{computational-verification-and-domain-coverage-argument-c1}

The script \texttt{verification/verify\_\allowbreak{}certificates.py} executes the exact rational construction over \(\mathbb{Q}\) (\texttt{fractions.Fraction}) and tests positive definiteness via unpivoted symmetric Gaussian elimination (Sylvester's
criterion: a symmetric matrix is strictly positive definite if and only if all \(n\) leading pivots are strictly positive).

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Check & Dimensions / Horizon & LMIs Checked & Result \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{I1\_\allowbreak{}mixed\_\allowbreak{}B1\_\allowbreak{}zero} & \(M=2, n=2, m=1, B_1=0, T=3\) & 30 FTG + 16 De Bruijn & All strictly PD (\texttt{PASS}) \\
\texttt{I2\_\allowbreak{}mode\_\allowbreak{}dependent\_\allowbreak{}embedding} & \(M=2, n=2, m=2\) (block \(\tilde{B}_h\)), \(T=1\) & 6 FTG + 4 De Bruijn & All strictly PD (\texttt{PASS}) \\
\texttt{I3\_\allowbreak{}M3\_\allowbreak{}mixed} & \(M=3, n=2, m=1, B_2=0, T=4\) & 363 FTG + 243 De Bruijn & All strictly PD (\texttt{PASS}) \\
\texttt{lemma\_\allowbreak{}L1\_\allowbreak{}random\_\allowbreak{}stress} & 60 seeded trials (\(M \le 3, n \le 3, m \le 2\)), discontinuous \(\Phi\) & 261 non-leaf FTG LMIs & All strictly PD (\texttt{PASS}) \\
\texttt{l0\_\allowbreak{}counterexample} & \(M=2, n=2, B_1=B_2=0\) & Exact norm, rotation, \(I_2 - A_1 A_1^\top\) & Confirmed (\texttt{PASS}) \\
\end{longtable}
}

\textbf{Domain-coverage argument for \texttt{C1}.} For each concrete instance \texttt{I1}--\texttt{I3}, \texttt{verify\_\allowbreak{}certificates.py} exhaustively enumerates every mode word \(w\) of length \(\le T+1\), evaluates the exact rational leaf
bound \(\max_{|w|=T+1} \|X_w\|_F^2 \le 1/2\), constructs every FTG(\(T\)) variable \((P_w, K_w)\), checks all \(M \sum_{r=0}^T M^r\) FTG LMIs, sums prefixes to form all \(M^T\) De Bruijn(\(T\)) nodes, and checks all \(M^{T+1}\) De Bruijn
LMIs with zero floating-point rounding. Thus \texttt{C1} completely covers the finite set of declared instances, the 60 seeded interior-LMI trials, and the \(l=0\) counterexample matrices. It does \textbf{not} prove \texttt{T1} or
\texttt{T2} across all \((M, n, m, \mathcal{F})\), which are established analytically in Sections 4.1--4.5.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Unresolved conflict with Remark 5 and unread paywalled reference:} Theorem 2 (\texttt{T2}) establishes that MDFS implies feasibility of the covariance-form De Bruijn LMIs (18) of Corollary 2 under Definitions 1--2. However, Remark
  5 of \texttt{arXiv:2306.11548v1} attributes a counterexample for Corollary 2 to Lee and Khargonekar (\emph{IEEE Trans. Autom. Control} 2009, Thm. 27 / Ex. 28, DOI \texttt{10.1109/TAC.2009.2012966}). Because that 2009 paper is paywalled
  and was not inspected from full text, the conflict is \textbf{unresolved}: the attributed counterexample may concern a different stabilizability notion, memoryless/fixed-order restriction, or LMI structure, or---if it genuinely
  contradicts \texttt{MDFS\ =\textgreater{}\ (18)} under Definitions 1--2---the block-input embedding would convert it into a contradiction of \texttt{T1}. Priority against Lee and Khargonekar (2009) is likewise unverified from full text.
\item
  \textbf{Hand-written proof (not machine-checked):} Theorems \texttt{T1} and \texttt{T2} rely on human/manual verification of the elementary proof in Section 4; neither theorem is formalized in Lean 4 or another interactive theorem prover.
\item
  \textbf{Finite computational verification only:} \texttt{C1} checks finite worked instances and seeded random trials; it serves as concrete sanity and certificate evidence rather than a proof of the universal theorems.
\item
  \textbf{Non-effective order bound \(T\) and non-minimality:} The horizon \(T\) comes implicitly from \(n\,\beta(1, T+1)^2 \le \frac{1}{2}\) using the unknown \(\mathcal{KL}\) decay function \(\beta\) of the stabilizing controller
  \(\Phi\). The proof does not yield an effective upper bound on \(T\) from \((A_h, B_h)\) alone, nor is \(l = T\) minimal in general.
\item
  \textbf{Open questions:} (i) Inspect Lee and Khargonekar (2009) in full text to resolve the Remark 5 / Corollary 2 scope discrepancy; (ii) formalize Lemmas 0--2 and Theorem 1 in Lean 4; (iii) characterize when minimal certificate order
  \(l^*\) strictly exceeds minimal controller memory \(l'\).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\subsection{6.1 Provenance and review}\label{provenance-and-review}

This discovery was produced through AI-assisted mathematical research and internal automated review (\texttt{review\_\allowbreak{}status:\ internally-reviewed}), including two independent blind cross-family automated referee checks of the proof and
Python verifier, plus deterministic exact-rational replay (\texttt{C1}). No external peer review or independent human mathematical refereeing has been performed. The definitions of UGAS, RFS, MDFS, FTG(\(T\)), and LMIs (13)/(18) were
verified against the open-access literature sources listed below; Lee and Khargonekar (2009) was not read from full text.

\subsection{6.2 Verification summary}\label{verification-summary}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Claim ID & Kind & Evidence method & Paper anchor \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{T1} & \texttt{theorem} & \texttt{analytical-proof} & \texttt{\#t1} \\
\texttt{T2} & \texttt{theorem} & \texttt{analytical-proof} & \texttt{\#t2} \\
\texttt{C1} & \texttt{construction} & \texttt{exact-computation} & \texttt{\#c1} \\
\end{longtable}
}

\subsection{6.3 References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  M. Della Rossa, G. Alves Lima, R. M. Jungers, and M. Jungers, \emph{Graph-Based Conditions for Feedback Stabilization of Switched and LPV Systems}, \emph{Automatica} 160 (2024), 111427, DOI: \texttt{10.1016/j.automatica.2023.111427}
  (\texttt{arXiv:2306.11548v1}).
\item
  G. Alves Lima, M. Della Rossa, and A. Girard, \emph{Feedback stabilization of switched systems under arbitrary switching: A convex characterization}, \emph{Automatica} 193 (2026), 113218, DOI: \texttt{10.1016/j.automatica.2026.113218}
  (\texttt{arXiv:2506.03759v2}).
\item
  A. A. Ahmadi, R. M. Jungers, P. A. Parrilo, and M. Roozbehani, \emph{Joint Spectral Radius and Path-Complete Graph Lyapunov Functions}, \emph{SIAM J. Control Optim.} 52(1) (2014), DOI: \texttt{10.1137/110855272}
  (\texttt{arXiv:1111.3427}).
\item
  J.-W. Lee and P. P. Khargonekar, \emph{Detectability and Stabilizability of Discrete-Time Switched Linear Systems}, \emph{IEEE Trans. Automatic Control} 54(3) (2009), DOI: \texttt{10.1109/TAC.2009.2012966} \emph{(paywalled secondary
  citation via Ref. 1 Remark 5; full text uninspected)}.
\end{enumerate}

\end{document}